\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb}
\usepackage[margin=27mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\title{Free generation by Kneser tetrations and the exclusion of successor}
\author{Etsuo Kato}
\date{31 December 2026}
\begin{document}
\maketitle
\clubpenalty=10000
\widowpenalty=10000
\begin{abstract}
We give a proof that the real Kneser tetrations for distinct bases above
\(e^{1/e}\) freely generate a group of germs at positive infinity.
Consequently no finite composition of these maps and their partial
inverses agrees with unit translation on a right ray. In the structure
with their graphs named separately, successor is not first-order
definable even with parameters and arbitrary unary predicates. The proof
uses a quantitative obstruction to holomorphic approximation of a change
of base. At a maximal height of a reduced word we isolate one transition
at its critical radius. Shorter subwords separate the other visits to
that height. When the two outside bases agree and there is no interior
visit, propagation of smallness reduces the height. Independently, the
same obstruction excludes every nonempty reduced relation holding for
all phases among affine conjugates of a mixed-base phase lift. A smooth
counterexample distinguishes the latter result from a general assertion
about circle diffeomorphisms.

\end{abstract}
\noindent\textbf{Keywords.} Kneser tetration, free groups, functional iteration,
Abel coordinates, holomorphic approximation, definability.

\textbf{MSC 2020.} 39B12, 20E05, 26A18.

\section{1. Statements and dependence of the
proofs}\label{statements-and-dependence-of-the-proofs}

Put \(B=(e^{1/e},\infty)\) and \(\mathcal I=(0,\infty)\). For each
\(b\in B\) take the normalized Kneser tetration \(T_b\), with
\(T_b(0)=1\), \(T_b(t+1)=b^{T_b(t)}\), and inverse \(A_b\). We use the
increasing real analytic branches with positive derivative from {[}2{]}.
For the named graphs we restrict \(T_b\) to \(\mathcal I\), with image
\((1,\infty)\). For germs we restrict to sufficiently far right rays.
All products act from right to left. We write \(\tau_s(t)=t+s\) and
\(\sigma=\tau_1\).

\subsection{Theorem 1.1. Freeness}\label{theorem-1.1.-freeness}

Every nonempty freely reduced finite word in the \(T_b\) and \(A_b\)
represents a nonidentity germ at \(+\infty\).

\subsection{Corollary 1.2. Successor}\label{corollary-1.2.-successor}

No finite word in these generators and their inverses agrees with
\(\sigma\) on a right ray. For every \(S\subseteq B\), the structure on
\(\mathcal I\) with the individual graphs of \(T_b\) for \(b\in S\)
named separately does not define \(\sigma\), even with parameters and
arbitrary unary predicates.

\textbf{Proof from Theorem 1.1.} Suppose a word represents \(\sigma\) as
a germ and freely reduce it to \(w\). The empty word gives the identity.
With one base, the remaining possibilities are superlinear positive
iterates and sublinear negative iterates by Section 2. Thus two distinct
bases \(b<c\) occur in \(w\). The recurrence gives \(T_bwA_b(x)=b^x\).
Hence
\[
\begin{gathered}
M_w=(T_bwA_b)^{-1}(T_cwA_c),\qquad \mu=\log_b c>1,\\
M_w(x)=\mu x,\qquad M_w w M_w^{-1}=\tau_\mu.
\end{gathered}
\]
As germs, \(M_w w M_w^{-1}\) and \(w\) are translations and commute.
Their formal commutator evaluates to the identity. Theorem 1.1 makes
evaluation injective on the free group, so these words commute there as
well. In a free group a commuting conjugate of a nontrivial element
equals that element or its inverse. Indeed the axis in the Cayley tree
is obtained by repeating the cyclically reduced core in both directions
and translating by the conjugating prefix. Off the axis displacement
increases by twice the distance to it. A commuting conjugate preserves
this minimum set, acts by translation there and has the same translation
length. Agreement with one of the two possible translations at a vertex
suffices by freeness of the vertex action. Thus
\(\tau_\mu=\tau_{\pm1}\), a contradiction.

The map \(\sigma\) is nonconstant and analytic on \(\mathcal I\), and
each \(T_b\) maps \(\mathcal I\) analytically onto \((1,\infty)\) with
positive derivative. By {[}1, Proposition 6{]}, a definition of
\(\sigma\) from the individual graphs, even with parameters and
arbitrary unary predicates, would give a single word defined and equal
to \(\sigma\) throughout \(\mathcal I\). Only finitely many symbols
occur in any such definition. Such a word would also give a germ. This
proves the second assertion. \(\square\)

The ternary graph with a variable base allows quantification over bases
and is a different structure {[}1{]}. Corollary 1.2 answers the question
about successor on a tail and on the full domain in {[}1, Section 8{]}.
For this particular target it rules out every exceptional tuple and
every word length, beyond the generic exclusion and the lower bound of
fourteen letters in {[}1{]}. It imposes no restriction on crossing
counts.

\subsection{Theorem 1.3. Independent
phases}\label{theorem-1.3.-independent-phases}

For \(b\ne c\) define the degree-one lift
\[
\varphi(v)=\lim_{N\to\infty,\ N\in\mathbb N}(A_cT_b(N+v)-N).
\]
Fix a finite label set \(I\) and arbitrary speeds \(d_i>0\). Put
\(L_i(z)=d_i z+q_i\), \(X_i=L_i^{-1}\varphi L_i\) with
\(q\in\mathbb R^I\). For any nonempty freely reduced formal word \(w\),
its evaluation \(W_q\) in the \(X_i\) fails to be real analytic at \(z\)
on an open dense set of pairs \((q,z)\). In particular no such word is a
translation for every phase vector, even with phase-dependent
translation amount. No nonzero power of \(\varphi\) is affine on an open
interval.

Theorems 1.1 and 1.3 both use Sections 2--3. Sections 4--6 prove Theorem
1.1 directly at the level of germs. Section 7 proves Theorem 1.3
independently of Sections 4--6. Section 8 considers the abstract smooth
version. Neither a phase limit nor a relation among limiting maps is
used to infer an exact relation among the original germs.

For historical context see Kneser {[}4{]} and Trappmann and Kouznetsov
{[}5{]}. The phase law and composition rule under channel hypotheses are
studied by Justus {[}6{]}, and {[}7, Theorem D(iv){]} includes
derivative convergence under strengthened hypotheses. We give the real
estimates we need below. The complex detection argument refines the
propagation of smallness in {[}3, Theorem 4.1{]} by keeping track of
both the radius and the required accuracy. For comparison, White {[}8{]}
studies unit translation and a power map, Cohen {[}9{]} treats
translations and rational powers, and Panazzolo {[}10{]} describes the
group generated by the positive affine maps and the exponential at
infinity. Those generating systems do not include the tetrations
considered here.

\section{2. Real and complex
estimates}\label{real-and-complex-estimates}

Throughout a proof the alphabet is finite. Unless otherwise specified,
positive constants \(\nu,C\) may change between estimates and may depend
on the alphabet and the fixed word. A disk estimate on a closed disk
refers to a holomorphic function on a neighborhood of that disk. \(T^j\)
denotes iteration, primes denote derivatives and \(\log\) is natural.

\subsection{Lemma 2.1. Growth}\label{lemma-2.1.-growth}

For \(T=T_a\), \(A=A_a\) on a tail,
\[
\begin{gathered}
\nu x^{-2}\le A'(x)\le Cx^{-1},\qquad \nu T(y)\le T'(y)\le CT(y)^2,\\
T(y+\epsilon)/T(y)^r\longrightarrow\infty
\end{gathered}
\tag{2.1}
\]
for every fixed \(\epsilon,r>0\).

\textbf{Proof.} The integer orbit grows to infinity by the recurrence
and absence of a positive fixed point. It eventually more than doubles
at every step. The two derivative bounds propagate from a compact
interval by \(A'(x)=A'(\log_a x)/(x\log a)\), since for large \(x\) one
has \((\log_a x)\log a\ge1\) and \((\log_a x)^2\log a\le x\). Invert to
get the bounds on \(T'\). If two large arguments are between fixed
positive powers of each other, their second logarithms differ by a
bounded amount. The upper bound on \(A'\) and two applications of the
Abel equation show that their \(A\) coordinates differ by \(o(1)\). This
proves the final assertion by contradiction along any bounded-ratio
subsequence. \(\square\)

\subsection{Lemma 2.2. Local
linearization}\label{lemma-2.2.-local-linearization}

For each fixed \(K\), on \(|h|\le K/T_b'(y)\),
\[
T_b'(y+h)/T_b'(y)=1+o(1)
\]
uniformly as \(y\to\infty\). The inverse branch about \(T_b(y)\) exists
on each fixed disk of radius \(K\) for large \(y\), with derivative
\(A_b'(T_b(y))(1+o(1))\) there.

\textbf{Proof.} Real analyticity on a compact unit interval, with a
small overlap at its ends, extends to a fixed complex neighborhood of
the tail by the entire exponential recurrence. The extensions agree on
overlaps by the identity theorem. Write \(T=T_b\) and descend \(j\) unit
steps to that compact interval, chosen so
\(T'(v-1)/T'(v)=1/((\log b)T(v))\le1/2\) above it. At the bottom the
derivative ratio tends uniformly to one. At every higher step use the
product identity
\[
\frac{T'(y+h)}{T'(y)}
=\frac{T'(y-j+h)}{T'(y-j)}
\exp\left((\log b)\sum_{i=1}^j[T(y-i+h)-T(y-i)]\right).
\]
As long as all lower derivative ratios have modulus at most two,
integration along the segments bounds the sum of absolute differences by
\(2|h|\sum_{i=1}^jT'(y-i)=O(K/T(y))\). The same bound works for every
partial ascent with the original \(h\). It closes the factor-two
induction and proves convergence. On a disk twice as large the
normalized map differs from the identity by a function with derivative
\(o(1)\). Integration on chords gives injectivity and Rouché's theorem
gives the asserted inverse disk. \(\square\)

\subsection{Lemma 2.3. Transition
estimates}\label{lemma-2.3.-transition-estimates}

Write \(P=A_cT_b\), \(\kappa=\log_c b\), \(\gamma=\log_c\kappa\). Then
\(P(y)-y\) is bounded and \(P'\) is bounded above and away from zero on
a tail. For integers \(m\ge0\) with \(y-m\) sufficiently large,
\[
|P(y)-m-P(y-m)|\le C/T_b(y-m-1). \tag{2.2}
\]
Also
\[
\begin{aligned}
T_c(P(y)-2)&=\kappa T_b(y-2)+\gamma,\\
T_c(P(y)-4)&=\kappa T_b(y-4)+\gamma+O(1/T_b(y-3)).
\end{aligned}
\tag{2.3}
\]
For some fixed \(\eta>0\) the transition has a holomorphic branch on
\(|h|\le\eta/T_b'(y-4)\) with \(P'(y+h)/P'(y)=1+o(1)\). In particular
\(T_c'(P(y)-4)\asymp T_b'(y-4)\).

\textbf{Proof.} The case \(b=c\) is immediate. Taking real logarithms
gives (2.3). For the first difference \(P(v+1)-1-P(v)\) use
\[
A_c(\log_c T_b(v)+\gamma)-A_c(\log_c T_b(v)).
\]
Its size is \(O(1/T_b(v-1))\) by (2.1). Summing gives (2.2), bounded
displacement by comparison with a compact interval, and locally uniform
convergence to the lift in Theorem 1.3. For the derivative, put
\(X=\log_c T_b(v)\). The ratio \(P'(v+1)/P'(v)\) is
\(A_c'(X+\gamma)/A_c'(X)\). On a tail \((\log A_c')'(X)=O(1/X)\):
differentiate the logarithm of the inverse recurrence to obtain
\[
(\log A_c')'(X)=-1/X+(\log A_c')'(\log_c X)/(X\log c).
\]
A bound \(C/X\) propagates from a compact interval after raising the
threshold. Thus the successive log ratios are uniformly summable. This
gives the derivative bounds and \(C^1\) convergence on translated unit
intervals. In particular the lift is a \(C^1\) diffeomorphism with
derivative bounded away from zero.

For the complex assertion put \(X=T_b(y-3)\) and
\(\zeta=T_b(y-4+h)-T_b(y-4)\). Choose \(\eta\) so small that
\(\Re b^\zeta>1/2\) on the disk of twice the stated radius by Lemma 2.2.
The right-hand side of the first equation in (2.3) becomes
\(\kappa b^{Xb^\zeta}+\gamma\). Its first logarithm to base \(c\) is
taken as
\[
\kappa Xb^\zeta+\gamma+\log_c(1+\gamma/(\kappa b^{Xb^\zeta})).
\]
The last term is uniformly exponentially small. The next logarithm is
\(\kappa(T_b(y-4)+\zeta)+\gamma+O(1/X)\), with the branch chosen by
factoring out \(\kappa X b^\zeta\). Both choices agree with the real
formulas. Apply \(A_c\) to this bounded perturbation of \(T_c(P(y)-4)\)
and add four. Cauchy's estimate in the variable \(T_b'(y-4)h\) bounds
the derivative of the remainder there by \(O(1/X)\) on the smaller disk.
Lemma 2.2 gives the derivative there as
\[
(1+o(1))\kappa T_b'(y-4)/T_c'(P(y)-4).
\]
Evaluation at the center proves both claims. \(\square\)

\section{3. A transition cannot be approximated past a critical
radius}\label{a-transition-cannot-be-approximated-past-a-critical-radius}

\subsection{Lemma 3.1. A slit disk
estimate}\label{lemma-3.1.-a-slit-disk-estimate}

Suppose \(f\) is holomorphic on a disk of radius \(R\) about zero with
\(|f|\le M\), and \(|f|\le m\le M\) on \([-r,r]\), \(0<r\le R/3\). On
\(|z|\le2R/3\) one has \(|f|\le M^{1-\omega}m^\omega\) with
\(\omega\ge \nu/\log(2R/r)\) for an absolute \(\nu>0\).

\textbf{Proof.} For \(w=z/r\) use \(g(w)=\log|w+\sqrt{w^2-1}|\) with the
square root asymptotic to \(w\) at infinity. It is harmonic off the slit
and extends continuously by zero there. Writing \(w=(\xi+\xi^{-1})/2\)
gives \(\operatorname{arcosh}(R/r)\le g\) on the outer circle and
\(g\le\operatorname{arsinh}(2R/(3r))\) on the inner disk. Compare
\(\log|f|\) with \(\log m+g\log(M/m)/\operatorname{arcosh}(R/r)\) by the
maximum principle. Put \(\rho=R/r\) and
\(d(\rho)=\operatorname{arcosh}\rho-\operatorname{arsinh}(2\rho/3)\).
Then
\[
d'(\rho)=\frac{1}{\sqrt{\rho^2-1}}-\frac{1}{\sqrt{\rho^2+9/4}}>0.
\]
Thus \(d(\rho)\ge d(3)>0\), and one may take
\(\omega=d(\rho)/\operatorname{arcosh}\rho\ge d(3)/\log(2\rho)\). Zero
bounds follow by a limit. \(\square\)

\subsection{Lemma 3.2. Detection}\label{lemma-3.2.-detection}

Let \(P=A_cT_b\) with \(c\ne b\), \(\Delta_y=T_b'(y-4)\) and
\(R_y=4/((\log b)\Delta_y)\). Given \(C_0>0\), there exists \(A_0>0\)
such that for all sufficiently large real \(y\) no holomorphic function
\(F\) on \(|h|\le R_y\) satisfies
\[
|F(h)-P(y)|\le C_0/\Delta_y,\qquad
|F(h)-P(y+h)|\le T_b(y-2)^{-A_0}
\tag{3.1}
\]
where the second condition is imposed only for real \(|h|\le R_y/2\).

\textbf{Proof.} In the coordinate \(\zeta=T_b(y-4+h)-T_b(y-4)\) the disk
covers \(|\zeta|\le3/\log b\) by Lemma 2.2. Write \(X=T_b(y-3)\) and
consider
\[
U=T_c(F-2),\qquad u=\kappa b^{Xb^\zeta}+\gamma .
\]
The expression for \(U\) is obtained by applying two exponentials to
\(T_c(F-4)\). By Lemmas 2.2--2.3 that last value is
\(\kappa T_b(y-4)+O(1)\), so \(|T_c(F-3)|\le CX\) and
\[
e^{-C_1X}\le |U|\le e^{C_1X},\qquad |u|\le e^{C_1X}.
\]
The constant depends on \(C_0\) and the bases, independently of the
requested accuracy exponent. On the real segment \(|\zeta|\le1/\log b\),
the inverse \(h\) lies in the prescribed real interval and
\(u=T_c(P(y+h)-2)\). On the line segment joining the two arguments of
\(T_c(\cdot-2)\) the derivative is at most \(e^{C_1X}\) after enlarging
\(C_1\): the same bounded perturbation estimate applies, and
\(\Delta_y\le C T_b(y-4)^2\). Thus (3.1) with exponent \(A_0\) gives
\(|U-u|\le e^{(C_1-A_0\log b)X}\) there. Lemma 3.1 gives on
\(|\zeta|\le2/\log b\)
\[
|U-u|\le 2e^{(C_1-\omega A_0\log b)X}
\]
with an absolute \(\omega>0\). Since \(\gamma\ne0\), take any
\(\zeta_0\) with \(b^{\zeta_0}=-\gamma/\kappa\). Choose
\(k\in\mathbb Z\) with \(2\pi k/\log b=X+O(1)\). The equation
\(Xb^\zeta=\zeta_0+2\pi ik/\log b\) has a solution
\(\zeta=(i\pi/2+O(1/X))/\log b\) in that disk. There \(u=0\),
contradicting the lower bound on \(U\) once \(\omega A_0\log b>2C_1+1\).
\(\square\)

\subsection{Lemma 3.3. Composition and oscillation of local
models}\label{lemma-3.3.-composition-and-oscillation-of-local-models}

\textbf{(a) Composition.} Suppose a fixed number of maps between
prescribed real centers have holomorphic models on disks of radii much
larger than \(H^k r\) for every fixed \(k\), where \(H\to\infty\).
Assume their center errors are at most \(\theta=o(rH^{-k})\) for every
fixed \(k\), and their derivatives on these disks differ from their
respective positive center derivatives by relative \(o(1)\), with center
derivatives between \(H^{-C}\) and \(H^C\). Then any fixed path, also
traversed backwards, is defined by the models on disks of radius \(Kr\)
at its start, for every fixed \(K\). Its derivative is constant up to
relative \(o(1)\), and for inputs in this disk, real path errors of at
most \(\theta\) per edge accumulate to at most \(H^{C'}\theta\) provided
the paths stay in the model neighborhoods. For uniformly bounded
derivatives and inverses one may instead take \(H=2\), radii divided by
\(r\) tending to infinity, and \(\theta=o(r)\).

\textbf{Proof.} On a disk of radius \(R\) with center derivative \(d\),
integration on chords gives injectivity and an image containing the disk
of radius \(dR/2\) about the model center value by Rouché's theorem.
Center offsets are negligible. The inverse derivative has the same
relative control. For a real edge from \(v\) to \(w\) modeled by \(f\)
with \(|f(v)-w|\le \theta\), one has \(|f^{-1}(w)-v|\le 2\theta/d\)
whenever the segment from \(f(v)\) to \(w\) lies in that image disk.
Starting within \(Kr\) of the prescribed center, each successive offset
is bounded by a fixed power of \(H\) times \(r\) by induction, so this
containment holds at every step. Each step costs at most a fixed power
of \(H\) in radius and in amplification of errors. In particular if the
real edges have model errors at most \(\theta\) along a family of real
paths, solving backwards along the models incurs error at most
\(H^{C'}\theta\). \(\square\)

\textbf{(b) Oscillation.} In coordinates centered at the starting point,
when the resulting model approximates a real map with Lipschitz constant
\(C\) on \([-r/2,r/2]\) to \(o(r)\), its derivative at zero is bounded
by \(C+o(1)\) and its oscillation on the disk of radius \(r\) is
\(O(r)\), independently of the accuracy exponent.

\textbf{Proof.} For the model \(F\), integration gives
\(|F(r/2)-F(-r/2)|=r|F'(0)|(1+o(1))\). The real approximation bounds the
left side by \(Cr+o(r)\). Relative derivative control and integration on
complex segments give the disk bound. \(\square\)

\section{4. A quantitative induction at maximal
height}\label{a-quantitative-induction-at-maximal-height}

Read a word in application order with steps \(+1\) for \(T_b\) and
\(-1\) for \(A_b\). A \emph{top word} is nonempty, freely reduced,
starts and ends at its maximum height and never exceeds it. Fix one
reference \(T=T_a\), \(A=A_a\) throughout the induction. At a top vertex
with value \(v\) record \(u=A(v)\). At all lower vertices keep the
actual value. For a top word \(D\) let \(\widehat D=ADT\). The top
coordinates, including the initial and final ones, will be denoted by
\(u_0,\ldots,u_r,u_{\mathrm{f}}\) in order, where \(u_0=u\) varies.

\subsection{Proposition 4.1. Separation from integer
translations}\label{proposition-4.1.-separation-from-integer-translations}

For each top word \(D\) there is an integer \(J\ge10\) with the
following property for all sufficiently large \(\lambda\). On any closed
interval \(E\) of length \(1/T(\lambda)\) on which all top coordinates
satisfy
\[
\lambda+J\le u_i\le T(\lambda-J) \quad\text{including }u_{\mathrm{f}}, \tag{4.1}
\]
and every vertex at depth \(1+k\) below the top with actual value \(v\)
satisfies
\[
T^k(v+J)\le T(\lambda-J), \tag{4.2}
\]
one has for every integer \(s\)
\[
\sup_{u\in E}|\widehat D(u)-u-s|>1/T(\lambda+J).
\tag{4.3}
\]
The quantifier order is
\[
\forall D\quad\exists J\ge10\quad\exists\lambda_0\quad
\forall\lambda\ge\lambda_0\quad\forall E\quad\forall s\in\mathbb Z,
\]
with \(E\) subject to the stated length and range conditions. Increasing
the fixed integer \(J\) preserves the assertion, after raising
\(\lambda_0\) if necessary. Indeed the admissible ranges shrink and the
lower bound in (4.3) decreases.

\subsection{Lemma 4.2. Test intervals and derivative
bounds}\label{lemma-4.2.-test-intervals-and-derivative-bounds}

Fix a top word \(D\) and an integer \(J\ge10\).

\textbf{(a)} Every sufficiently large \(u\) is the center of an interval
of length \(1/T(\lambda)\) satisfying (4.1)--(4.2), with
\(\lambda\to\infty\) as \(u\to\infty\) and \(\lambda+J\le u-2\).

\textbf{(b)} For every sufficiently large \(\lambda\), on any interval
satisfying (4.1)--(4.2), put \(H=T(\lambda-2)\). In recorded coordinates
every subpath derivative lies between \(H^{-C}\) and \(H^C\), and the
derivatives with respect to the initial coordinate of the quantities on
the left of (4.2) are at most \(H^C\).

\textbf{Proof.} At the center let the lowest height be \(n+1\) below the
top and put \(z=A^n(u)\). All top coordinates lie between \(T^n(z-C)\)
and \(T^n(z+C)\) for a fixed \(C\). Indeed at depth \(1+k\) the actual
value has form \(T^{n-k}(z+O(1))\). A downward step uses \(A_b=(A_bT)A\)
and an upward step \(T_b=T(AT_b)\). Bounded changes can be absorbed by a
bounded change in \(z\) since the finitely many positive iterates have
derivative at least one on a tail. At the top boundary the recorded step
is simply a transition. This proves the bounds by following the letters.

For part (a) let \(m\) be the smallest top coordinate at the center and
take \(\lambda=m/2\). For \(n=0\) the upper bound with room to spare is
immediate. For \(n\ge1\), \(m/2-J>T^n(z-C-1)\) eventually by (2.1) and
monotonicity with expanding iterates. The left sides of (4.2) are
bounded by \(T^n(z+C+J)\) by expansion. Thus \(T(m/2-J)>T^{n+1}(z-C-1)\)
dominates \(T^n(z+C+J)\), since \(T(z-C-1)>z+C+J+1\) eventually. These
bounds persist on the test interval by the derivative estimate below,
applied until a first possible exit. The margins at the center exceed
one.

For (b), observe that (4.1)--(4.2) bound all recorded values and all
intermediate iterates in (4.2) by \(H\). They tend uniformly to infinity
because the initial coordinate is at least \(\lambda+J\) and each fixed
prefix map tends to infinity. At the top boundary the recorded edges are
transitions. On lower edges both input and output are at most \(H\).
Hence by (2.1) and Lemma 2.3 every subpath derivative in recorded
coordinates lies between \(H^{-C}\) and \(H^C\), and the derivatives of
the left sides in (4.2) are at most \(H^C\) as well. Since
\(H^C/T(\lambda)\to0\), no first exit from the specified ranges is
possible within half the test length starting from the center above.
Restriction to a subpath with the same top preserves the depths and both
conditions for the same \(J\), or a smaller one. The extra margin inside
the iterates in (4.2) will be used in Section 6. \(\square\)

We now deduce Theorem 1.1. The proof of Proposition 4.1 begins
immediately afterwards and continues through Section 6.

\textbf{Proof of Theorem 1.1 from Proposition 4.1.} A relation (an
identity germ) must be balanced. Indeed fix the reference \(T\) and
write \(T_b=T(AT_b)\). Moving the powers of \(T\) to the left writes the
formal word as \(T^h k\) with \(h\) its total height and \(k\) a product
of conjugates \(T^{-j}(AT_b)^{\pm1}T^j\) for integers \(j\). Conjugating
everything by \(T^{-M}\) on the left and \(T^M\) on the right makes
every index nonnegative. Each conjugate then has bounded displacement by
Lemmas 2.1 and 2.3, as does the finite product. A nonzero \(h\)
contradicts identity by superlinear growth of \(T\) and sublinear growth
of \(A\). Cyclic reduction of a nontrivial reduced balanced relation
leaves a nonempty word. Cut at a maximum of its walk to get a top word,
still an identity germ by conjugation. Apply Proposition 4.1 with
\(s=0\) on a test interval from Lemma 4.2(a). \(\square\)

\textbf{Separating the top visits.} We prove Proposition 4.1 by strong
induction on length. Assume it for shorter top words with the same
reference base. All constants of the following finite interval selection
are fixed before choosing \(J\). Suppose on \(E\) that
\[
|u_{\mathrm{f}}-u_0-s|\le 1/T(\lambda+J). \tag{4.4}
\]
Exclude the final visit from the list of pairs. There is a fixed
\(L\ge0\) and a closed subinterval \(E'\subset E\) of length
\(1/T(\lambda+L)\) on which
\[
\operatorname{dist}(u_i-u_j,\mathbb Z)\ge 1/T(\lambda+L)
\qquad(0\le i<j\le r). \tag{4.5}
\]
Indeed process the pairs successively. From an interval of length
\(1/T(\lambda+k)\) the image in \(u_i\) contains an interval of length
\(1/T(\lambda+k+1)\) by Lemma 4.2(b) and (2.1). The subword between the
visits is a shorter top word with the same recorded coordinates. Its
hypotheses hold at \(\lambda+k+1\) once \(J\ge k+1+J_{ij}\), where
\(J_{ij}\) is its induction constant. Indeed
\(\lambda+k+1+J_{ij}\le\lambda+J\), \(\lambda+k+1-J_{ij}\ge\lambda-J\),
and the left side of (4.2) can only decrease when \(J\) is replaced by
\(J_{ij}\) at the same depth. The variation of \(u_j-u_i\) on the
current interval is \(o(1)\). If it ever lies within \(1/4\) of an
integer there is just one such integer to test, and otherwise no
shrinking is needed for this pair. The induction hypothesis gives a
point at distance greater than \(1/T(\lambda+k+1+J_{ij})\) from that
integer. By the derivative upper bound, half this separation persists on
a one-sided subinterval of length \(1/T(\lambda+k+2+J_{ij})\). This
suffices for the updated bound. At a step with no nearby integer we can
still shrink to the same length. The finite sum of the increments
\(2+J_{ij}\) serves as \(L\), including zero for an empty list. Take
\(J\ge L+40\) throughout, increasing it further if required below.

\section{5. An unequal pair at the
top}\label{an-unequal-pair-at-the-top}

An interior top visit has an incoming \(T_b\) and outgoing \(A_c\) with
\(b\ne c\) by reduction. It gives a transition \(P=A_cT_b\) between
lower values. At the seam, the final incoming \(T_b\) and initial
outgoing \(A_c\) may use the same base. Assume first that there is at
least one unequal pair, counting the seam. We show (4.4) is impossible.

\subsection{5.1. Integer shifts and control of the
seam}\label{integer-shifts-and-control-of-the-seam}

Evaluate at the center of \(E'\). Choose one unequal pair as the
distinguished visit \(\ast\), with top coordinate \(u_{\ast}\), using
\(u_0\) for the seam. Choose an integer \(m_{\ast}\) so that
\[
Y=u_{\ast}-m_{\ast}\in[\lambda+L+12,\lambda+L+13),\qquad
\epsilon=1/T(Y-8).
\]
For each other visit choose an integer \(m_i\) so
\[
Y-1+\epsilon\le Y_i=u_i-m_i\le Y-\epsilon,\qquad Y_{\ast}=Y.
\tag{5.1}
\]
The placement (5.1) is possible by (4.5), since
\(\epsilon<1/T(\lambda+L)\) for large \(\lambda\). The shifts are fixed
as the input varies locally. By (4.1) they are nonnegative, and
\(m_0+s\ge0\) as well by (4.4) at the final visit. Let \(b_i\) and
\(c_i\) be the bases of the incoming letter \(T_{b_i}\) and outgoing
letter \(A_{c_i}\) at visit \(i\), respectively. Use incoming shift
\(k_i=m_i\) and outgoing shift \(m_i\), except \(k_0=m_0+s\). Write
\(\xi_i\) for the actual value just before the incoming forward letter,
and \(\chi_i\) for the value just after the outgoing inverse letter.
Thus \(\xi_0=A_{b_0}T(u_{\mathrm{f}})\) and \(\chi_0=A_{c_0}T(u_0)\) at
the seam. Set \(y_i=\xi_i-k_i\) at the center.

The local model from incoming to outgoing value is
\[
M_i(v)=m_i+A_{c_i}T_{b_i}(v-k_i).
\tag{5.2}
\]
For the seam this becomes a translation by \(-s\) if the two bases
agree. To check the model, write the actual coordinates as
\(A_{b_i}T(u_{\mathrm{in}})\) and \(A_{c_i}T(u_{\mathrm{out}})\), with
\(u_{\mathrm{in}}=u_{\mathrm{out}}\) except at the seam. Subtracting
\(k_i,m_i\) from the respective arguments leaves top coordinates
agreeing to (4.4). Apply (2.2) to the two transitions
\(A_{b_i}T,A_{c_i}T\) and use the bounded derivative of
\(P_i=A_{c_i}T_{b_i}\). Since \(P_i(A_{b_i}T(w))=A_{c_i}T(w)\), the
model error for inputs within \(o(\epsilon)\) of the center in all
recorded coordinates is bounded by
\[
C/T(Y_i-1-\epsilon/4)+C/T(\lambda+J).
\tag{5.3}
\]
Here and below the margin \(\epsilon/4\) absorbs the local variation for
sufficiently large centers. This argument handles either sign of \(s\)
without applying a large translation to a complex argument.

\subsection{5.2. Comparison at two different
levels}\label{comparison-at-two-different-levels}

For \(j=2,4\) the precise comparison needed is
\[
T_{b_i}(y_i-j)=T(Y_i-j+e_{ij}),\qquad |e_{ij}|\le 1/T(Y-7).
\tag{5.4}
\]
In fact (2.2) for \(A_{b_i}T\) with shift \(k_i+j\) gives
\[
y_i-j=A_{b_i}T(Y_i-j)+O(1/T(Y_i-j-1-\epsilon/4)+1/T(\lambda+J)).
\]
Apply the bounded derivative of its inverse \(AT_{b_i}\) and note that
\(Y_i-j-1-\epsilon/4\ge Y-6\) by (5.1). Thus the error is
\(O(1/T(Y-6))=o(1/T(Y-7))\) by (2.1), which proves (5.4) with error
\(o(\epsilon)\). Moreover \(T_{b_i}'(y_i-4)\) is comparable to
\(T'(Y_i-4+e_{i4})\) by differentiating the exact coordinate map
\(AT_{b_i}\) at \(y_i-4\), without differentiating an error term.

Write \(\Delta_{\ast}=T_{b_{\ast}}'(y_{\ast}-4)\),
\(\mathcal P=T_{b_{\ast}}(y_{\ast}-2)\). For every fixed \(C,A_0>0\) and
all other visits,
\[
\frac{\Delta_{\ast}}{H^C T_{b_i}'(y_i-4)}\longrightarrow\infty,\qquad
H^C\mathcal P^{A_0}/T(Y_i-1-\epsilon/4)\longrightarrow0.
\tag{5.5}
\]
For the first comparison,
\((\log T')'(v)=(\log a)T'(v-1)+(\log T')'(v-1)\) is eventually at least
\(\nu T'(v-1)\) by iteration from a compact interval. By (5.1) and the
error bounds in (5.4), the interval from \(Y_i-4+e_{i4}\) to
\(Y-4+e_{\ast 4}\) has length at least \(\epsilon/2\). Integrate over
its last \(\epsilon/2\). The logarithm of
\(\Delta_{\ast}/T_{b_i}'(y_i-4)\) is at least
\(\nu\epsilon T(Y-6)-O(1)\), which dominates \(\log H\) by (2.1). For
the second comparison the numerator base \(\mathcal P\) is
\(T(Y-2+o(\epsilon))\) while \(Y_i-1-\epsilon/4\ge Y-2+3\epsilon/4\). To
compare the required powers set \(p=Y-2+e_{\ast 2}\),
\(t_i=Y_i-1-\epsilon/4\) and
\[
q_i=\frac{\log T(t_i)}{\log\mathcal P}
=\frac{T(t_i-1)}{T(p-1)}.
\]
As \(t_i-p\ge\epsilon/2\) eventually, a second use of the recurrence
gives
\[
\log q_i=(\log a)\int_{p-2}^{t_i-2}T'(v)\,dv
\ge \nu\epsilon T(Y-5).
\]
Here \(p-2\ge Y-5\) and we used (2.1). Thus \(q_i\to\infty\). Since
\(\mathcal P=T(p)>H\), the quotient in the second comparison is at most
\(\mathcal P^{C+A_0-q_i}\to0\). This proves (5.5). The same error
conclusion holds for the distinguished visit itself and for the term
\(1/T(\lambda+J)\) in (5.3), by the fixed margins. Finally
\(\Delta_{\ast}\) exceeds every fixed power of \(H\) and \(\mathcal P\)
exceeds every fixed power of \(\Delta_{\ast}\) by (2.1).

\subsection{5.3. Recovering the distinguished pair from the
others}\label{recovering-the-distinguished-pair-from-the-others}

Between top visits the remaining edges have both actual values below the
top. They admit holomorphic models with relative derivative variation
\(o(1)\) on disks of radius \(H^{-C}\) for a sufficiently large fixed
\(C\), by Lemmas 2.1--2.2 and (4.2). Indeed both the input and output of
each forward map, or of its inverse, are bounded by \(H\). Their
derivatives and inverse derivatives are bounded by powers of \(H\). The
other top visits are modeled by (5.2) with radii from Lemma 2.3, or
exactly affine models. By (5.5) all these disks are larger than
\(H^k/\Delta_{\ast}\) for every fixed \(k\) eventually.

Start at the distinguished incoming value and traverse the complementary
path backwards to its outgoing value, using inverse models. Denote the
resulting map by \(G\). It recovers the outgoing coordinate from the
incoming one without using the distinguished model. Lemma 3.3(a) applies
with \(\varrho=4/((\log b_{\ast})\Delta_{\ast})\). Its real input
interval of radius \(\varrho\) is covered by varying \(u\) inside
\(E'\). Indeed, the center has margin \(1/(2T(\lambda+L))\), the
incoming coordinate derivative is at least \(H^{-C}\) and
\(\Delta_{\ast}\) dominates \(H^C T(\lambda+L)\) by (5.4) and (2.1). In
fact \(\Delta_{\ast}\ge \nu T(Y-5)\) and \(Y-5\ge\lambda+L+7\). This
applies also to \(\xi_0\) via the final recorded coordinate. All
variations of recorded values on this restricted interval are
\(O(H^{C'}/\Delta_{\ast})=o(\epsilon)\). Thus (5.3) holds along the
actual real paths, and
\(G(\xi_{\ast})=\chi_{\ast}+o(\mathcal P^{-A_0})\) along these paths for
every fixed \(A_0\). This includes the empty complementary path,
interpreted as identity.

With \(\xi_{\ast}\) now fixed at its center value, put
\[
F(h)=G(\xi_{\ast}+h)-m_{\ast}\qquad (|h|\le\varrho).
\]
By (5.3) for the chosen pair this holomorphic function approximates
\(A_{c_{\ast}}T_{b_{\ast}}(y_{\ast}+h)\) on the real diameter to the
same accuracy. The real transition has bounded derivative, so Lemma
3.3(b) bounds the model's oscillation by \(C_0/\Delta_{\ast}\) with
fixed \(C_0\), enlarging it to include the center error. Lemma 3.2 gives
a contradiction.

\section{6. Equal outside bases and no interior
visit}\label{equal-outside-bases-and-no-interior-visit}

The remaining case has \(r=0\) and \(D=T_cD_1A_c\). The shorter top word
\(D_1\) is nonempty by reduction. This also shows that Section 5 covers
the initial length two without any induction assumption.

Set \(x=A_cT(u)\), with \(x_0\) its value at the midpoint of \(E\), and
\(g(x)=D_1(x)-x-s\). Since \(D_1(x)=A_cT(u_{\mathrm{f}})\), (4.4) and
the bounded derivative of \(A_cT\) allow us to replace
\(u_{\mathrm{f}}\) by \(u+s\). Apply (2.2) between \(u\) and \(u+s\)
starting from the smaller argument, which is at least \(\lambda+J-1\).
For a constant \(\delta>0\) we obtain
\[
|g(x)|\le C/T(\lambda+J-2)
\qquad (|x-x_0|\le\delta/T(\lambda)).
\tag{6.1}
\]
\textbf{A bound along the extended interval.} Put \(X=x_0+4(1+|s|)^2\).
Let \(n\ge1\) be the maximum depth of \(D_1\) relative to its own top
and \(z=A^n(x_0)\). At input \(x_0\) a deepest vertex has value
\(w=z+O(1)\). More generally at any large input \(t\) every value at
relative depth \(k\) is \(T^{n-k}(A^n(t)+O(1))\). This follows by the
same letter induction as in the proof of Lemma 4.2, now retaining actual
values even at the top of \(D_1\).

In particular \(|s|\le 2T^n(z+C)+1\) by (6.1). Increasing the constant
gives
\[
a^X\le T^n(z+C').
\]
Indeed a unit increment of the innermost argument absorbs any fixed
power of the output by (2.1), and another unit absorbs exponentiation to
base \(a\) by the recurrence and expansion of \(T^{n-1}\). Thus for
\(x_0\le t\le a^X\) all values of \(D_1\) are at most \(T^n(z+C'')\).
All these constants are independent of \(J,\lambda,s\). Choose \(J\)
large enough that \(z+C''\le w+J\). The vertex \(w\) is at depth \(1+n\)
in \(D\), so (4.2) bounds the entire extended path by
\(T(\lambda-J)<H\).

\textbf{Propagation.} By Lemmas 2.1--2.2 the function \(g\) extends to
each disk of radius \(R=H^{-C}\) centered on this interval and is
bounded there by \(M=H^C\) for a sufficiently large fixed \(C\). Indeed
each actual edge has derivative bounded by a fixed power of \(H\) on a
disk of inverse polynomial radius, and finitely many such losses
suffice. The extensions agree on overlaps containing real intervals. By
Lemma 3.1 applied at \(x_0\) with (6.1), on the concentric disk of
radius \(R/2\)
\[
\log(M/|g|)\ge \nu\,T(\lambda+J-3)/T(\lambda-1)
\ge T(\lambda+J-4).
\]
Here \(\log(2RT(\lambda)/\delta)=O(T(\lambda-1))\). Advance in steps of
at most \(R/4\). The disk of radius \(R/4\) about the next center lies
in the disk of radius \(R/2\) about the preceding center. Hadamard's
three-circles theorem at radii \(R/4,R/2,R\) retains at least half the
lower bound for \(\log(M/|g|)\) on the disk of radius \(R/2\) about the
new center. The number of steps is at most \(H^{C'}\) since
\(a^X\le H\). By the recurrence \(T(\lambda+J-4)\ge a^{a^H}\), which
dominates \(2^{H^{C'}}\log M\). Hence \(|g|\le1\) on \([X,a^X]\).

\textbf{Descent.} It follows that \(|D_1(t)-t|\le1+|s|\le\sqrt t\)
throughout this last interval. Passing to \(v=A(t)\) and using (2.1)
yields
\[
|\widehat D_1(v)-v|\le C/\sqrt{T(v)}
\qquad(A(X)\le v\le A(X)+1).
\]
As \(\lambda\to\infty\), \(x_0=A_cT(u)\to\infty\) uniformly and hence
\(A(X)\to\infty\). Apply Lemma 4.2(a) at the midpoint of this unit
interval with the induction constant \(J_1\) for \(D_1\). The test
interval is contained in it, with \(v\ge\lambda_1+J_1+1\) there. By
(2.1) the bound is smaller than \(1/T(\lambda_1+J_1)\), contradicting
(4.3) for \(D_1\) and integer zero. This completes the proof of
Proposition 4.1, and hence of Theorem 1.1. \(\square\)

\section{7. Independent phases with arbitrary
multiplicities}\label{independent-phases-with-arbitrary-multiplicities}

\textbf{Proof of Theorem 1.3.} Write the letters in application order as
\(X_{i_j}^{\varepsilon_j}\) for \(1\le j\le \ell\), with signs \(\pm1\),
and write \(z_j\) for the successive outputs starting at \(z_0=z\). The
argument of the forward lift in each edge is
\[
\xi_j=L_{i_j}(z_{\alpha_j}),\qquad
\alpha_j=
\begin{cases}
j-1 & \text{if }\varepsilon_j=+1,\\
j & \text{if }\varepsilon_j=-1.
\end{cases}
\]
Thus an inverse edge is recorded at its output. We induct on \(\ell\).
First, on an open dense set the \(\xi_j\) are pairwise distinct modulo
one. For \(\ell=1\) this condition is vacuous. Otherwise suppose
\(\xi_k=\xi_j+m\) on a nonempty open set for \(j<k\) and an integer
\(m\). Changing variables from \((q,z)\) to \((q,z_{\alpha_j})\) is a
homeomorphism. The intervening word from vertex \(\alpha_j\) to
\(\alpha_k\) agrees there with the affine map
\(L_{i_k}^{-1}\tau_m L_{i_j}\). For a proper nonempty subword this
contradicts induction. An empty subword means adjacent signs \(-,+\),
and equality for open phases forces equal labels, excluded by reduction.

If the intervening word is the entire word, the first sign is positive
and the last negative. With \(i=i_1\), \(h=i_\ell\), the middle word
then agrees on an open set with
\[
X_h L_h^{-1}\tau_m L_i X_i^{-1}
=L_h^{-1}\varphi\tau_m\varphi^{-1}L_i=L_h^{-1}\tau_m L_i.
\]
Again induction applies unless the middle is empty, when independence
forces \(i=h\), also impossible. Each coincidence modulo one is closed
and has empty interior by local constancy of an integer difference. This
proves the separation assertion.

Fix a separated pair \((q,z)\) and suppose \(W_q\) real analytic at
\(z\). Its derivative is positive by Lemma 2.3, so it and its inverse
have local holomorphic extensions. Put \(P=A_cT_b\). Take
\(y_1=\xi_1+N\) for a large positive integer \(N\). For some fixed
\(0<\delta<1/4\) choose \(y_j\in\xi_j+\mathbb Z\) for \(j>1\) with
\[
y_1-1+\delta\le y_j\le y_1-\delta.
\]
With \(m_j=y_j-\xi_j\) use the models \(P(v+m_j)-m_j\) for
\(\varphi(v)\). On \(|v-\xi_j|\le\delta/2\) for real \(v\), (2.2) passed
to the limit bounds the errors for all \(j\) by
\[
C/T_b(y_1-2+\delta/2)=o(T_b(y_1-2)^{-A_0})
\]
for every fixed \(A_0\). For \(j>1\) the radii \(\eta/T_b'(y_j-4)\)
divided by \(1/T_b'(y_1-4)\) tend to infinity by (2.1). Their
derivatives have relative variation \(o(1)\) by Lemma 2.3.

To isolate the first edge, let \(V\) denote the remaining product. For a
positive first sign use \(\varphi=L_{i_1}V^{-1}W_q L_{i_1}^{-1}\)
locally, and for a negative sign use
\(\varphi=L_{i_1}W_q^{-1}V L_{i_1}^{-1}\). Replace only the edges in
\(V\) by the indicated models or their local inverses. Put
\(R=4/((\log b)T_b'(y_1-4))\). By Lemma 3.3(a) with bounded derivatives,
the resulting function is holomorphic on the disk of radius \(R\) about
\(\xi_1\). It approximates the first model to the displayed accuracy on
the real interval \([\xi_1-R/2,\xi_1+R/2]\). The exact analytic edges
have relative derivative variation \(o(1)\) on shrinking disks of radius
much larger than the target radius. The oscillation bound of Lemma
3.3(b) applies since \(\varphi\) is Lipschitz. Adding \(N\) to the
output and using input \(\xi_1+h\) now contradicts Lemma 3.2 at \(y_1\).
This proves nonanalyticity on the separated set, including the
single-letter case.

With one label and speed one, a nonzero power affine on an interval
would be affine for an open set of translated input and phase pairs.
This proves the last claim. \(\square\)

\subsection{Corollary 7.1. Powers and one marked
factor}\label{corollary-7.1.-powers-and-one-marked-factor}

An all-phase identity of blocks \(X_i^e\) requires free reduction to the
empty word after expanding powers. If exactly one block uses
\(\varphi^e\tau_m\) in place of \(\varphi^e\) for a nonzero integer
\(m\), an all-phase identity is impossible.

\textbf{Proof.} The extra translation becomes \(\tau_{m/d_i}\) in the
common coordinate. Cyclically permute the identity to isolate it at one
end. The remaining word must be a translation, hence reduces to the
empty word by Theorem 1.3, forcing \(m=0\). \(\square\)

Thus the independent-phase test places no bound on how often a prefix
class may occur. In the coupled case \(d_i=(\varphi^{n_i})'(p)\) with
distinct integers \(n_i\), a constant speed ratio on any interval would
make \(\varphi^{n_i-n_j}\) affine on its image under \(\varphi^{n_j}\)
by integration. In particular each such ratio takes irrational values on
every nondegenerate interval.

\section{8. What survives for general
lifts?}\label{what-survives-for-general-lifts}

Let each factor be \(f_j=L_{i_j}^{-1}H_j L_{i_j}\) for increasing
degree-one lifts \(H_j\). If the product is \(\tau_{b(q)}\) for all
phases, then \(b(q+td)=b(q)\) since changing all phases this way
conjugates the product by a translation. The function \(b\) is
continuous and periodic in each phase. For rationally independent speeds
it is constant, since a Fourier coefficient at frequency \(k\) must
vanish unless \(k\cdot d=0\).

For \(C^1\) diffeomorphisms put \(s_i=q_i/d_i\), \(g_0=\mathrm{id}\) and
\(g_j=f_j g_{j-1}\). Then
\[
\partial_{s_i} b=\sum_{j:i_j=i}
\left(\frac1{g_{j-1}'(z)}-\frac1{g_j'(z)}\right).
\]
Indeed the partial derivative of a factor with respect to its own shift
at fixed input is \(f_j'-1\), and the outer derivative at its output is
\(1/g_j'\) by the chain rule. For constant \(b\) a singly occurring
label therefore has a translation as its factor. Also, writing
\(F_s=\tau_{-s}F\tau_s\), a translation between two occurrences can be
combined with them as
\[
F_s^u\tau_t F_s^v=\tau_{-s}(F^u\tau_t F^v)\tau_s.
\]
This identity alone does not preserve an alphabet of powers of \(F\).

\subsection{Example 8.1. A smooth lift with an all-phase
relation}\label{example-8.1.-a-smooth-lift-with-an-all-phase-relation}

Let \(c=2/5\), \(\epsilon=1/100\) and
\(U=[1/10-\epsilon,1/10+\epsilon]+\mathbb Z\). Let \(\beta\) be a
nonidentity smooth increasing diffeomorphism commuting with integer
shifts and supported in \(U\), obtained by adding a sufficiently small
periodic bump to the identity. Set \(\psi=\tau_c\beta\). No nonzero
power of \(\psi\) is a translation. Indeed the five translates of \(U\)
by \(jc\), \(0\le j<5\), are disjoint modulo one, so on \(U\) we have
\(\psi^{5e}=\tau_{2e}\beta^e\) for every integer \(e\). The endpoints
force any translation here to have amount \(2e\), whereas a moved point
of \(\beta\) cannot return under a nonzero iterate.

Take \(x,y\) to be the two phase conjugates of \(\psi\) at speed one and
phases \(q_1,q_2\). Set \(h=x^{-1}y\), \(h_j=x^jhx^{-j}\) and
\([u,v]=uvu^{-1}v^{-1}\). The word
\[
[[h_0,h_1],[h_0,h_2]]
\]
is formally nontrivial. Indeed \(x,h\) form a free basis by the
substitution \(y=xh\), and any reduced product of nonzero powers of
\(h_j\) with adjacent indices different expands with nonzero intervening
powers of \(x\). The displayed commutator is reduced in these three
symbols.

The support of \(h\) lies in \((U-q_1)\cup(U-q_2)\). For \(j=1,2\) its
image under \(x^j\) lies within \(4\epsilon\) of that union translated
by \(jc\), since the bump displaces points by at most \(2\epsilon\).
Thus \([h_0,h_j]\) can be nontrivial only if \(q_1-q_2\) lies within
\(6\epsilon\) of \(\pm jc\) modulo one. Overlap with the same component
is impossible. The two sets of target residues are separated by
\(1/5>12\epsilon\), so one inner commutator always vanishes. The word is
the identity for every phase vector.

Near zero the entire two-sided orbit under translation by \(c\) avoids
\(U\), so on a common interval \(\psi^n(p)=p+nc\) for all integers
\(n\). The same example therefore has coupled speeds identically one
there, even for distinct powers. Global exclusion of translation powers
alone gives no local variation of speed ratios.

\section{9. Scope and further
questions}\label{scope-and-further-questions}

\textbf{Choice of branch.} Theorems 1.1 and 1.3 and the germ assertion
of Corollary 1.2 use only one real analytic solution per base on a right
ray, with positive derivative and \(T_b(t+1)=b^{T_b(t)}\) there. Indeed
the recurrence forces divergence for \(b>e^{1/e}\), and local real
analyticity on a compact interval of the ray provides the starting
neighborhoods in Lemma 2.2. No normalization at zero is used in those
proofs. For two different solutions at the same base, \(\gamma=0\) in
Lemma 3.2 and the zero used in the proof disappears. The definability
assertion also requires the global hypotheses of {[}1, Proposition 6{]}.

\textbf{Limits of the results.} The germ proof uses arbitrarily large
real arguments and complex disks centered there. It requires no
continuation through a singularity. It gives a separate statement for
every finite word, with constants depending on that word. It gives no
uniform separation constant as the word or bases vary. The phase
argument establishes nonanalyticity on an open dense set of pairs,
leaving exceptional fixed phase vectors outside its conclusion. Neither
proof classifies additive relations among distinct iterates of the phase
lift or general relations among lifts from several different base pairs.

\section{AI assistance}\label{research-assistance}

OpenAI ChatGPT (GPT-6.3 Astra) assisted with mathematical research, checking and restructuring proofs, drafting and revision.
Anthropic Claude Opus 5.6 proposed the complex approximation obstruction and the smooth counterexample. It also proposed the proof of freeness by separating visits to the maximum and the proof of the independent-phase theorem by separating phase arguments.
Google Gemini 3.1 Pro proposed the shift covariance, derivative identity and translation combination in Section~8.
Claude Opus 5.6 and Gemini 3.1 Pro also reviewed the manuscript and checked the notation and presentation of subsequent revisions.
The paper reformulates the induction with depth-dependent bounds and supplies the disk and error estimates used in the proofs.


\newpage
\begingroup
\small
\begin{thebibliography}{10}
\setlength{\itemsep}{3pt}
\setlength{\parsep}{0pt}
\bibitem{r1} E. Kato, \href{https://hexagonmath.org/2612.12195v3}{Named iterates and a variable base: limits of arithmetic recovery}, Hexagon 2612.12195v3 (2026).
\bibitem{r2} E. Kato, \href{https://hexagonmath.org/2612.06091v2}{Abel functions for exponential maps: Kneser's construction, sharp growth and analytic dependence}, Hexagon 2612.06091v2 (2026).
\bibitem{r3} E. Kato, \href{https://hexagonmath.org/2612.08229v2}{Change of base in tetration defines the integers}, Hexagon 2612.08229v2 (2026).
\bibitem{r4} H. Kneser, \href{https://doi.org/10.1515/crll.1950.187.56}{Reelle analytische Lösungen der Gleichung \(\varphi(\varphi(x))=e^x\) und verwandter Funktionalgleichungen}, J. reine angew. Math. 187 (1950), 56--67.
\bibitem{r5} H. Trappmann and D. Kouznetsov, \href{https://doi.org/10.1007/s00010-010-0021-6}{Uniqueness of holomorphic Abel functions at a complex fixed point pair}, Aequationes Math. 81 (2011), 65--76. \href{https://arxiv.org/abs/1006.3981}{arXiv:1006.3981}.
\bibitem{r6} J. Justus, \href{https://doi.org/10.5281/zenodo.21346804}{A Phase Law for Mixed-Base Tetration: Logarithmic Tails, Cocycle Structure, and Singular Asymptotics}, preprint (2026).
\bibitem{r7} J. Justus, \href{https://doi.org/10.5281/zenodo.21361968}{The Mixed-Base Tetration Phase Map Is a Circle Diffeomorphism}, preprint (2026).
\bibitem{r8} S. White, \href{https://doi.org/10.1016/0021-8693(88)90030-0}{The group generated by \(x\mapsto x+1\) and \(x\mapsto x^p\) is free}, J. Algebra 118 (1988), 408--422.
\bibitem{r9} S. D. Cohen, \href{https://doi.org/10.1093/qmath/46.1.21}{The group of translations and positive rational powers is free}, Q. J. Math. 46 (1995), 21--93.
\bibitem{r10} D. Panazzolo, \href{https://doi.org/10.1093/qmath/hax032}{\(\mathrm{PSL}(2,\mathbb C)\), the exponential and some new free groups}, Q. J. Math. 69 (2018), 75--117. \href{https://arxiv.org/abs/1509.00783}{arXiv:1509.00783}.
\end{thebibliography}
\endgroup
\end{document}